\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Pass@k without replacement and the finite-pool correction}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Pass@k without replacement]{Pass@k without replacement and the finite-pool correction}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\keywords{pass@k, sampling without replacement, finite population, polynomial approximation, Hahn polynomials, partial identification}
\newcommand{\E}{\mathbb E}

\hypersetup{pdfkeywords={pass@k, sampling without replacement, finite population, polynomial approximation, Hahn polynomials, partial identification}}
\begin{document}
\begin{abstract}
A task has a finite pool of $M$ candidates. Success means finding at least one correct answer in a uniform sample of $k$ distinct candidates. Given population reports through budget $m<k$, we determine the largest possible ambiguity up to polynomial factors by a product formula. In the range $m/\sqrt{k\log k}\to\infty$ and $m/k\to0$, its logarithm is $-(1-k/(2M)+o(1))m^2/k$, uniformly for $M\ge k$. The transition occurs at $m$ of order $\sqrt k$. Given interval reports at arbitrary budgets, two linear programs give simultaneous sharp bounds throughout each unreported gap. For point reports one pair of programs suffices for all gaps.
\end{abstract}
\maketitle

\section{The report problem}
Let $J$ be the number of incorrect candidates in a pool of size $M$. Arbitrary dependence is allowed in producing the pool. Conditional on the pool, inspect $k$ distinct candidates uniformly without replacement. Put
\[
 K_{jk}=\frac{\binom jk}{\binom Mk},\quad F_k=\E K_{Jk},\quad \mathrm{pass}@k=1-F_k
 \qquad(0\le j,k\le M),
\]
where $\binom jk=0$ for $j<k$. The hypergeometric expression occurs in the estimator of Chen et al.\ \cite{C}. Here the target is the coverage of the finite pool itself. No verifier ranks the sampled answers. Success requires only that one correct candidate be present. For extrapolation to fresh conditionally independent attempts the moment functions are powers of a latent failure probability \cite{S}.

Let $A\subseteq\{1,\ldots,M\}$ be the set of reported budgets. Subtract success intervals from one to obtain failure intervals $[l_a,u_a]$. The compatible failure-count laws form
\begin{equation}\label{poly}
 \mathcal P=\{p\ge0:\ \textstyle\sum_jp_j=1,\quad
 l_a\le p^\top K_a\le u_a\ (a\in A)\},
\end{equation}
where $K_a$ denotes column $a$. Indeed any such law is realized by generating a pool with the indicated number of incorrect entries. We assume feasibility. The population of tasks may carry arbitrary probability weights.

A gap is a maximal consecutive block of unreported budgets in $\{1,\ldots,M\}$. Define $\sigma_k=(-1)^{\#\{a\in A:a>k\}}$.

\begin{theorem}\label{main}
For each gap $G$ there are $p^-,p^+\in\mathcal P$ such that
\begin{equation}\label{gap}
 (p^-)^\top K_k\le p^\top K_k\le(p^+)^\top K_k
 \qquad(p\in\mathcal P,\ k\in G).
\end{equation}
If all reports are point values, one pair works for all unreported budgets after replacing $K_k$ in \eqref{gap} by $\sigma_k K_k$. Each law may be taken to have at most $|A|+1$ atoms.
\end{theorem}

In the interval case, minimize and maximize $\sum_{k\in G} p^\top K_k$ over \eqref{poly}. For point reports sum $\sigma_k p^\top K_k$ over all unreported budgets. The theorem implies that every optimizer of the sum attains all its component optima. Thus two linear programs give a whole gap, or the entire curve with point reports. Taking vertices gives the support bound since at most $|A|$ independent report constraints can be active. In particular any independent random budget supported in one gap has sharp success bounds obtained by averaging pointwise endpoints.

\section{The cost of extrapolation}

Suppose the population failure probabilities $F_1,\ldots,F_m$ are known. Write $W_{M,m,k}$ for the largest difference in pass@$k$ between two populations agreeing on those reports. The maximum ranges over the report vector as well as the populations. For fresh conditionally independent draws, Dewasurendra \cite{D} obtains the diameter by approximating $x^k$ on $[0,1]$, with transition at $k$ of order $m^2$. The finite pool changes both the function and the approximation set. Its size enters even the leading exponential rate.

For $1\le j\le N$ let
\[
 c_j(N)=\prod_{i=0}^{j-1}\frac{N-i}{N+2+i},\qquad c_0(N)=1.
\]
\begin{theorem}\label{diameter}
For $0\le m<k\le M$ put $r=m+1$ and $D=c_r(k)/\sqrt{c_r(M)}$. Then
\begin{equation}\label{sandwich}
 \frac{2\sqrt{2r+1}}{k+1}D\ \le W_{M,m,k}\le
 \min\left\{8kD,\ 2\sqrt{\prod_{i=0}^{m}\frac{k-i}{k+1+i}},\ 1\right\}.
\end{equation}
The limits below hold uniformly over $M\ge k$ as $k\to\infty$.
If $m/\sqrt{k\log k}\to\infty$ and $m/k\to0$, then
\[
 \log W_{M,m,k}=-\left(1-\frac{k}{2M}+o(1)\right)\frac{m^2}{k}.
\]
Moreover $W_{M,m,k}\to0$ if and only if $m/\sqrt k\to\infty$, and $W_{M,m,k}\to1$ if $m/\sqrt k\to0$.
\end{theorem}

\begin{proof}
Write $K_k^{(N)}(j)=\binom jk/\binom Nk$. The first $m+1$ columns, including the constant, span all polynomials of degree at most $m$. Thus
\begin{equation}\label{dual}
 W_{M,m,k}=2\min_{\deg P\le m}\max_{0\le j\le M,\ j\in\mathbb Z}
             |K_k^{(M)}(j)-P(j)|.
\end{equation}
Indeed the dual of this uniform approximation problem maximizes the pairing with signed measures of total variation norm at most one annihilating those polynomials. The positive and negative parts have equal mass, at most $1/2$, so doubling gives a difference of probabilities by adding the same missing mass on each side. The converse follows by halving any such difference. Also $W_{M,m,k}\le W_{N,m,k}$ for $k\le N\le M$. Restricting a pool to a uniform $N$-subset preserves all its reports through budget $N$ by nested sampling.

We give the discrete orthogonal calculation using the beta-binomial correspondence of \cite{DKS}. Take $T$ uniform on $[0,1]$ and $J$ conditionally binomial with parameters $N,T$, so $J$ is uniform on the grid. Write $P_j$ for the shifted Legendre polynomial normalized at one, with squared norm $1/(2j+1)$ on $[0,1]$. Set
\[
 Q_j(J)=\E(P_j(T)\mid J),\qquad R_j=Q_j/c_j(N)
       \qquad(0\le j\le N).
\]
The conditional law of $T$ is beta with parameters $J+1,N-J+1$. Thus conditional expectation takes a monomial $T^j$ to a degree-$j$ polynomial in $J$ with leading coefficient $1/((N+2)\cdots(N+j+1))$. The reverse operator on $J^j$ gives leading coefficient $N(N-1)\cdots(N-j+1)$. The two maps are adjoint, preserve the degree filtration, and their composition on $P_j$ must therefore equal $c_j(N)P_j$. Consequently the $R_j$ are orthogonal for the uniform grid law and
\[
 \E(R_j(J)\mid T)=P_j(T),\qquad
 \|R_j\|_2^2=\frac1{(2j+1)c_j(N)} .
\]
Since $\E(K_k^{(N)}(J)\mid T)=T^k$, expansion in this basis gives
\[
 K_k^{(N)}=\sum_{j=0}^k\frac{(2j+1)c_j(k)}{k+1}R_j .
\]
Indeed integrating the Rodrigues formula
$P_j(t)=(d/dt)^j[t^j(t-1)^j]/j!$ by parts gives
$\int_0^1t^kP_j(t)\,dt=c_j(k)/(k+1)$.

The first omitted component in grid $L^2$ proves the lower bound in \eqref{sandwich}. The squared error of truncation is
\[
 \sum_{j=r}^k \frac{2j+1}{(k+1)^2}
                  \frac{c_j(k)^2}{c_j(N)} .
\]
The ratio $c_j(k)/\sqrt{c_j(N)}$ decreases in $j$. The norm is therefore at most $c_r(k)/\sqrt{c_r(N)}$. Passing to the grid maximum costs at most $\sqrt{N+1}$. Take $N=\min(M,4k^2)$. If $N<M$, then
\[
 -\log c_r(N)\le \frac{r(r+1)}{N-r+1}\le1.
\]
Using \eqref{dual} gives $8kD$ as claimed. For $N=k$, multiplying the squared error by $k+1$ gives a telescoping sum. Indeed if $b_j=\prod_{i<j}(k-i)/(k+1+i)$ with indices from zero, then $b_j-b_{j+1}=(2j+1)c_j(k)/(k+1)$ and $b_{k+1}=0$. This gives the second upper bound. It tends to zero if $m/\sqrt k\to\infty$ since $b_r\le e^{-r^2/(2k)}$. Finally
$\log c_r(N)=-r(r+1)/N+O(r^3/N^2)$ for $r=o(k)$, uniformly in $N\ge k$. The two bounds involving $D$ prove the stated rate.

For the converse, averaging a grid approximant under the binomial law at parameter $t$ gives a polynomial of degree at most $m$ approximating $t^k$ on $[0,1]$ with no larger error $\epsilon$. For fixed $A>0$ and $k>2A$ its modulus on $[0,1-A/k]$ is at most $\epsilon+e^{-A}$. Extrapolating this polynomial to one gives
\[
 1-\epsilon\le(\epsilon+\exp(-A))
 \cosh\left(m\operatorname{arcosh}\frac{k+A}{k-A}\right).
\]
This follows by rescaling the Chebyshev polynomial to the shorter interval. A polynomial bounded by one there that exceeded the Chebyshev value outside would, after scaling down to agree outside, have a difference changing sign at all successive extrema and vanishing outside. This contradicts the degree bound, with constant polynomials immediate.
Along $m\le C\sqrt k$ the hyperbolic cosine is at most $\exp(3C\sqrt A)$ for large $k$. Choosing $A$ large forces $\epsilon$ bounded away from zero. For $m=o(\sqrt k)$ the hyperbolic cosine tends to one for every fixed $A$, giving $\liminf \epsilon\ge1/2$ after letting $A$ grow. Apply \eqref{dual}.
\end{proof}

For instance, at $M=k$ the leading coefficient in the exponent is $1/2$, while at $M/k\to\infty$ it tends to one. The second bound in \eqref{sandwich} needs only $m,k$ and remains valid if different tasks have different pool sizes, all at least $k$, by restricting each pool to size $k$.

\section{Signs of the optimality conditions}
The use of dual bases for discrete moment bounds goes back to Pr\'ekopa \cite{P}. We give the sign argument for sparse columns and two-sided interval constraints.

\begin{lemma}\label{positive}
Suppose $K$ is replaced by a square matrix whose first column is one and whose minors on increasing indices are strictly positive. Then Theorem~\ref{main} holds for that matrix.
\end{lemma}
\begin{proof}
Minimize one target column $K_k$ over \eqref{poly} and take an optimal vertex. Its objective is a nonnegative combination of the active inward constraint normals modulo the constant column. We may choose a basis of active normals with the same property. Indeed a linear dependence modulo constants allows elimination of a positive coefficient while retaining nonnegativity. Extend to a basis by active normals with zero coefficients. For an equality either orientation is allowed.

The basis consists of the constant, a subset of signed report columns, and some coordinate vectors corresponding to zero entries of the vertex. Write $B$ for the selected column indices including zero and $I$ for the complement of the selected coordinate indices. Then $|B|=|I|$. Restoring column signs to positive orientation, compute the coefficients from
\[
 K_{I,B}\lambda=K_{I,k}.
\]
The sign of each coefficient is the sign of the permutation sorting the replaced column indices in Cramer's rule. For $j\notin I$ the coordinate coefficient is
\[
 K_{jk}-K_{j,B}\lambda=
 \frac{\det K_{(I,j),(B,k)}}{\det K_{I,B}},
\]
where the last row and column are appended without sorting. Its sign also depends only on the relative orders. Consequently the basis proves optimality for every $k$ in the same gap. The argument applies to maximization by negating the objective.

For point reports every reported column can be included in the basis, since they and the constant are independent. To see this, first quotient by their span, perform the elimination on active coordinate vectors, and then restore the equalities. Now $B=\{0\}\cup A$, and only coordinate coefficients require a sign test. Multiplication by $\sigma_k$ cancels the column permutation sign in every appended determinant. The same two bases therefore suffice across all gaps.
\end{proof}

\section{The Pascal matrix and singular data}
The Pascal matrix $L_{jk}=\binom jk$ has nonnegative minors. For a direct proof, start with the identity and, on sweep $r=1,\ldots,M$, add row $i-1$ to row $i$ for $i=M,\ldots,r$ in decreasing order. After sweep $r$ row $i$ has coefficients of $x^{i-\min(i,r)}(1+x)^{\min(i,r)}$. Each addition is multiplication by a bidiagonal matrix with nonnegative minors. Cauchy--Binet proves the assertion, preserved by the column normalization defining $K$.

Let $D$ be the adjacency matrix of the path on $0,\ldots,M$. For $t>0$ all minors of $e^{tD}$ on increasing indices are positive. Indeed on exterior powers the infinitesimal action moves one index one step into a vacant site with coefficient one. No signs occur because indices do not cross. The resulting graph on subsets of a fixed size is connected, so its exponential is entrywise positive by the power series. Its entries are the minors, by differentiating the exterior power action. Therefore $e^{tD}K$ has strictly positive minors by Cauchy--Binet and invertibility of $K$. Divide each row by its first entry to obtain $K(t)$ as in Lemma~\ref{positive}, with $K(t)\to K$.

Let $R(t)$ be the matrix of constant and reported columns of $K(t)$ and $R=R(0)$. Keeping the original report intervals by a direct limit could lose feasible competitors. Instead, in the interval case enlarge both sides by $\|K(t)-K\|_{\max}$. Every original competitor stays feasible. Compactness gives a subsequential limit of the two optimizing laws, which is feasible and satisfies \eqref{gap}.

For point reports let $b$ be the vector of prescribed moments including one. Write $u$ for the uniform law, $\varepsilon=\sqrt t$, and prescribe
\[
 b(t)=(1-\varepsilon)b+\varepsilon R(t)^\top u .
\]
For every $p\in\mathcal P$ the positive mixture $(1-\varepsilon)p+\varepsilon u$ meets these equations up to an error $O(t)$. Since $R$ has full column rank, correcting with $R(t)(R(t)^\top R(t))^{-1}$ costs $O(t)$ in every coordinate. The corrected vector stays nonnegative and has mass one. Thus all competitors can be approximated under the same point reports, and passage to a convergent subsequence proves the signed comparison. This completes the proof of Theorem~\ref{main}. \qed

\section{Rounded reports}
Take $M=6$, $.49\le F_1\le.51$ and $.29\le F_2\le.31$. The lower failure law has masses $.195,.160,.645$ at $0,3,4$. The upper law has masses $.144,.585,.271$ at $1,2,6$. To verify all four missing budgets, the following inequalities hold on the seven possible counts:
\begin{align*}
 K_3&\ge K_2-.3 K_1,& K_4&\ge .5 K_2-.2 K_1,\\
 K_k(j)&\le (j-1)(j-2)/20 &&(3\le k\le6),
\end{align*}
where $K_k(j)=K_{jk}$. The upper envelope has expectation $(30F_2-12F_1+2)/20$. Substitution gives the sharp success intervals
\[
 \begin{array}{c|cccc}
 k&3&4&5&6\\ \hline
 \mathrm{pass}@k&[.729,.863]&[.729,.957]&[.729,1]&[.729,1].
 \end{array}
\]
One task distribution attains all lower endpoints and another attains all upper endpoints. If report intervals are simultaneous confidence intervals, inclusion of the true report vector implies simultaneous coverage of every derived interval, with no additional multiplicity adjustment.

\end{document}